\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage[a4paper,textwidth=151mm,textheight=229mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{28,65,94}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\CT}{\mathcal C_{\mathrm{top}}}
\newcommand{\CS}{\mathcal C_{\mathrm{sm}}}
\newcommand{\ii}{\mathrm i}
\newcommand{\BB}{\mathcal B}
\newcommand{\J}{\mathcal J}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\AUG}{\mathcal A}
\newcommand{\vp}{\varepsilon}
\newcommand{\cyc}{\mathsf C}
\title[Algebraic knots in concordance]{Linear independence of algebraic knots\\ in concordance}
\author[Renxun Huang]{\NoCaseChange{Contributed by Renxun Huang}}
\date{}
\hypersetup{pdftitle={Linear independence of algebraic knots in concordance},
  pdfauthor={Renxun Huang},pdfcreator={},pdfproducer={},bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\begin{document}

\begin{abstract}
We prove that nontrivial algebraic knots are linearly independent
in the locally flat topological knot concordance group and hence
in the smooth concordance group. The proof combines twisted
Blanchfield pairings with Fourier analysis of the jumps of the
Levine--Tristram signature.
\end{abstract}
\maketitle

\section{Introduction}

Do the nontrivial algebraic knots freely generate a subgroup of the
smooth knot concordance group $\CS$? Does the same hold in the locally
flat topological knot concordance group $\CT$?

Rudolph \cite{Rud} first asked this question in 1976 without specifying
the category. An algebraic knot is the link of an irreducible complex
plane curve singularity, oriented by the complex structure. In both
groups we consider oriented knots in $S^3$ under connected sum.

\begin{theorem}\label{thm:main}
Let $K_1,\ldots,K_r$ be pairwise nonisotopic nontrivial algebraic
knots. If $a_1,\ldots,a_r\in\Z$ satisfy
\[
                 \sum_{i=1}^r a_i[K_i]=0\quad\text{in }\CT,
\]
then $a_1=\cdots=a_r=0$. In particular, the nontrivial algebraic
knots freely generate a subgroup of each of $\CT$ and $\CS$.
\end{theorem}

This answers both parts of Problem~1.39 in the new Kirby list
\cite{K3} in the affirmative.

We use $-K$ for the mirror of $K$ with orientation reversed.
A relation in $\CT$ says that a connected sum of signed copies of
the $K_i$ bounds a locally flat disc in $B^4$. The smooth assertion
follows by forgetting the smooth structure of a slice disc.
The smooth question is also related to the slice--ribbon conjecture.
By Miyazaki's theorem \cite[Corollary~8.4]{Miy}, a nonempty reduced
sum of this kind cannot be ribbon. See also \cite{HP} for results
on ribbon sums of iterated cables.

\subsection{What the ordinary signatures detect}
Write $P_{p,q}$ for the cable of $P$ with longitudinal winding $p$
and meridional coefficient $q$, using the preferred longitude.
For the unknot $U$ we write $U_{p,q}=T_{p,q}$. The nontrivial
algebraic knots are precisely the iterated torus knots
\begin{equation}\label{eq:word}
 K_0=U,\qquad K_j=(K_{j-1})_{p_j,q_j}\quad (1\le j\le r),
 \qquad K=K_r,
\end{equation}
where $p_j,q_j>1$ are coprime in each pair, $p_1<q_1$, and
\begin{equation}\label{eq:growth}
                 q_{j+1}>p_{j+1}p_jq_j\quad(1\le j<r).
\end{equation}
We have ordered the first pair using the symmetry of the torus knot.
For this convention see \cite[\S1]{HKL} and \cite[\S1.1]{CKP}.
In particular $p_j<q_j$ at every stage.

Litherland \cite[Theorems~1 and~3]{Lit} used signatures to prove
independence of the positive torus knots and to show that an algebraic
knot cannot be concordant to a sum of two or more nontrivial algebraic
knots. For a general relation the cabling formula itself explains a
difficulty. In the difference $[P_{p,q}]-[T_{p,q}]$ the averaged
signature depends on $P$ and $p$ alone. For example, put
$D_q=(T_{2,3})_{2,q}$. The element
\begin{equation}\label{eq:example}
           [D_{13}]+[T_{2,15}]-[D_{15}]-[T_{2,13}]
\end{equation}
has vanishing signatures. In fact it vanishes in Levine's algebraic
concordance group, by the construction of Livingston and Melvin
\cite{LM}. Hedden, Kirk and Livingston \cite[Theorems~1 and~2]{HKL}
proved that \eqref{eq:example} has infinite order in $\CT$ and
exhibited an infinite-rank free abelian subgroup of the algebraic
kernel generated by combinations of algebraic knots.

Conway, Kim and Politarczyk \cite[Theorem~1.1]{CKP} proved
topological independence for families of arbitrary cabling depth.
They fix a prime power $p$ as the winding at every stage and take
the last $q_r$ to be prime and coprime to each earlier $q_j$.
Their use of metabelian Blanchfield pairings is the starting point
for our proof. If the windings vary, a cover chosen for one summand
can have nontrivial homology coming from several stages of another.
Moreover, when $q_r$ is composite, characters of prime order can
lose part of the information needed to identify the companion.

\subsection{How one summand is recovered}
For a word \eqref{eq:word} put
\[
                M(K)=p_rq_r,\qquad m(K)=p_1\cdots p_r,
                \qquad m(U)=1.
\]
Choose $K=P_{p,q}$ with $pq$ maximal in a slice sum, and a prime
$n\mid p$. In the $n$-fold branched cover the last stage of $K$
contributes a group of characters
\[
       \bigl\{(\alpha_1,\ldots,\alpha_n)\in
       (\tfrac1q\Z/\Z)^n:\ \textstyle\sum_j\alpha_j=0\bigr\}.
\]
The deck generator permutes these coordinates cyclically. We will use
a full prime-power factor $d=\ell^{v_\ell(q)}$ of $q$ with
$d>2$ and $d\nmid m(P)$.
The inequality \eqref{eq:growth} guarantees such a factor.

A slice disc provides a subgroup of characters on which the twisted
obstruction vanishes. There is no initial reason why this subgroup
should contain a character with a prescribed component on $K$ and
small support elsewhere. We prove that the $d$-part of the displayed
group pairs with a single other group of the same order, and that
every character on the first extends across this pair by zero on
all other groups. The key observation is that a single nonzero
coordinate on the projected subgroup determines a whole orbit of
$n$ coordinate homomorphisms. The local signatures force each such
orbit to occur at least twice. The order of the subgroup then forces
equality and gives the prescribed extensions.

The second group might at first come from an inner cabling stage.
The torus contribution to the twisted signature jumps is a difference
of translates of a rational-valued function supported on a finite
subgroup of $\R/\Z$. Averaging over the paired characters detects the
order of this subgroup, even in the presence of integer-valued
companion jumps. Maximality of $pq$ forces the partner to be an outer
stage. A Fourier coefficient then identifies the ordered pair $(p,q)$
and the opposite sign. At this point the two torus contributions
cancel. What remains of the ordinary jumps of the companions determines
them by Proposition~\ref{prop:recover} below.

\subsection*{AI disclosure}
This document was fully generated by AI.
I claim no credit for the results. I decided to make the document public because
it may be of interest to others, and because not everyone has access to the same
models. Anyone interested in working through the details and writing an
exposition is welcome to do so.

\section{Ordinary signature jumps and cabling}\label{sec:ordinary}

Write $\T=\R/\Z$, $e(x)=\exp(2\pi\ii x)$ and $C_d=\frac1d\Z/\Z$.
We regard a finitely supported function on $\T$ as a measure by
taking its values to be the masses. For a positive integer $a$ set
\[
   (S_a f)(x)=f(ax),\qquad
   \widehat f(v)=\sum_{x\in\T} f(x)e(vx)\quad(v\in\Z).
\]
Each mass has $a$ preimages under multiplication by $a$. Summing over
these preimages gives
\begin{equation}\label{eq:lift}
      \widehat{S_a f}(v)=
      \begin{cases}
           a\widehat f(v/a),&a\mid v,\\
           0,&a\nmid v.
      \end{cases}
\end{equation}
We say $f$ is
$C_d$-invariant if $f(x+1/d)=f(x)$ for every $x$. Equivalently,
\begin{equation}\label{eq:period}
            \widehat f(v)=0\qquad\text{whenever }d\nmid v.
\end{equation}
Translation multiplies the $v$th coefficient by $e(-v/d)$.
The coefficients determine a finitely supported function, since
the Vandermonde matrix on the distinct numbers $e(x)$ in its
support is invertible.

Let $j_K(x)$ be half the right limit minus half the left limit of
the Levine--Tristram signature at $e(x)$, in the direction of
increasing $x$. We choose the convention $j_{T_{2,3}}(1/6)=-1$.
These jumps are integers and are supported at roots of the Alexander
polynomial. In particular they vanish at $0$ and at all points of
prime-power order. Indeed $\Delta_K(1)=\pm1$, whereas
$\Phi_{\ell^h}(1)=\ell$ for a prime $\ell$ and $h\ge1$.
By Litherland's satellite formula \cite[Theorem~2]{Lit},
\begin{equation}\label{eq:cable-jump}
                  j_{P_{p,q}}=j_{T_{p,q}}+S_p j_P .
\end{equation}

\subsection{The first two contributions to the Fourier transform}
Define the periodic sawtooth function by
\[
  \BB(y)=
   \begin{cases}
      y-\lfloor y\rfloor-\tfrac12,&y\notin\Z,\\
      0,&y\in\Z .
   \end{cases}
\]
For $a,b>1$ coprime, write $\bar a$ for an inverse of $a$ modulo $b$
and define
\begin{equation}\label{eq:g}
     g_{a,b}(x)=
     \begin{cases}
         -2\BB(\bar a x),& x\in C_b,\\
         0,&x\notin C_b .
     \end{cases}
\end{equation}
We shall use this function with either order of the two parameters.
For $N\ge2$ put $c_N(v)=\cot(\pi v/N)$ if $N\nmid v$ and $c_N(v)=0$
otherwise. The finite transform of the sawtooth is
\begin{equation}\label{eq:cot}
  \sum_{k=0}^{N-1}\BB(k/N)e(vk/N)=-\frac{\ii}{2}c_N(v),
  \qquad \widehat g_{a,b}(v)=\ii c_b(av).
\end{equation}
For $z=e(v/N)\ne1$ the first identity follows by summing
$\sum_{k=0}^{N-1} k z^k=-N/(1-z)$ and $\sum_{k=1}^{N-1}z^k=-1$.
At $z=1$ it follows from oddness. The second identity is a change
of variable.

For $M=pq$ put $b_M(x)=2\BB(x)$ on $C_M$ and zero elsewhere.
The torus signature formula \cite[Proposition~1]{Lit} can be written
\begin{equation}\label{eq:torus-j}
            j_{T_{p,q}}=b_M+S_p g_{p,q}+S_q g_{q,p}.
\end{equation}
In fact, at $x=k/M$ with $p\nmid k$ and $q\nmid k$, write
$k\equiv qi+pj\bmod M$, where $0<i<p$ and $0<j<q$.
For $0<k<M$ the sum $i/p+j/q$ is $k/M$ or $k/M+1$.
In the first case the right side of \eqref{eq:torus-j} is $1$ and
in the second it is $-1$, as required. At multiples of $p$ or $q$
the nonzero terms cancel. This explains the value of $\BB$ at
integers.

\begin{lemma}\label{lem:first}
For $K=P_{p,q}$ as in \eqref{eq:word},
\[
       \widehat j_K(1)=-\ii\cot(\pi/M(K)),\qquad
       \widehat{g_{p,q}+j_P}(1)=
          \ii\bigl(\cot(\pi p/q)-\gamma(P)\bigr)\ne0 ,
\]
where $\gamma(U)=0$ and $\gamma(P)=\cot(\pi/M(P))$ for $P\ne U$.
\end{lemma}

\begin{proof}
By \eqref{eq:cable-jump} and \eqref{eq:torus-j},
\begin{equation}\label{eq:correction}
          j_K-b_{pq}=S_p(g_{p,q}+j_P)+S_qg_{q,p}.
\end{equation}
Both terms on the right have zero first coefficient by \eqref{eq:lift}.
Using \eqref{eq:cot} gives the first identity and then the second.
If $P\ne U$, the inequality $q>pM(P)$ implies
$0<\gamma(P)<\cot(\pi p/q)$. If $P=U$, vanishing would force
$q=2p$, contrary to coprimality.
\end{proof}

\begin{proposition}\label{prop:recover}
Let $P,Q$ be algebraic knots, allowing the unknot, and let $d>1$.
If $d\nmid m(P)$ and $j_P-j_Q$ is $C_d$-invariant, then $P=Q$.
\end{proposition}

\begin{proof}
The first Fourier coefficients agree. Lemma~\ref{lem:first}
distinguishes the unknot and determines $M=M(P)=M(Q)$ in the
nontrivial case, since $\cot(\pi/M)$ is strictly increasing for
$M\ge6$. Write $P=P'_{p,q}$. The coefficients of $j_P-b_M$
at positive indices below $\sqrt M$ come entirely from the first
term of \eqref{eq:correction}, since $p<\sqrt M<q$.
The first nonzero one is at $p$, by Lemma~\ref{lem:first}.
It is among the coefficients we know, because $d\nmid m(P)$
implies $d\nmid p$.

Write $Q=Q'_{a,b}$. If $d\mid a$, then $a\nmid p$, and also
$b\nmid p$ since $b>\sqrt M$. Equation~\eqref{eq:correction} for
$Q$ would give a zero coefficient at $p$, a contradiction. Thus $d\nmid a$, and the same first
nonzero index gives $a=p$, whence $b=q$.

Subtracting the common torus contribution leaves
$S_p(j_{P'}-j_{Q'})$. By \eqref{eq:lift} and \eqref{eq:period},
$j_{P'}-j_{Q'}$ is $C_{d'}$-invariant for $d'=d/\gcd(d,p)$.
Since $d\nmid p\,m(P')$, we still have $d'\nmid m(P')$.
Induction on the number of stages of $P$ proves the result.
\end{proof}

\begin{example}\label{ex:loss}
The divisibility hypothesis describes an actual loss of information.
For fixed $p,q$ and $d\mid p$, the difference
$j_{P_{p,q}}-j_{Q_{p,q}}=S_p(j_P-j_Q)$ is always $C_d$-invariant.
Thus even knowing all moments with $d\nmid v$ cannot distinguish
these two companions. We will choose $d$ using the size of the last
cabling parameter.
\end{example}

\section{Characters of cyclic covers}\label{sec:cover}

Fix a prime $n$. For an oriented knot $K$ let $M_K$ be zero surgery,
$\Sigma_n(K)$ the cyclic branched cover, and
\[
 A_n(K)=H_1(\Sigma_n(K);\Z),\qquad
 H_n(K)=\Hom(A_n(K),\Q/\Z).
\]
We write $\tau$ for the deck transformation associated to a positive
meridian. The group $A_n(K)$ is finite since $\Delta_K$ does not
vanish at any $n$th root of unity. We give $H_n(K)$ the nonsingular
linking form transported from $A_n(K)$ by linking duality.
The endomorphism $\tau-1$ is invertible on $A_n(K)$. Indeed, the
Alexander module modulo $\tau-1$ is zero by a Seifert matrix
presentation at $1$, and $A_n(K)$ is its quotient by $\tau^n-1$.
In particular $1+\tau+\cdots+\tau^{n-1}=0$ on $A_n(K)$.

\subsection{Local signatures}
Set $R=\C[t,t^{-1}]$, with involution given by complex conjugation
and $t\mapsto t^{-1}$. We use the metabelian representation of
\cite[\S4.1]{BCP2}. Write $\phi$ for abelianization, $\mu$ for a
meridian, and $[w]_n$ for the class in $A_n(K)$ of the based lift
of a word of exponent sum zero. For $\chi\in H_n(K)$ let
\begin{equation}\label{eq:rep}
 \begin{split}
  \rho_\chi(w)&=\cyc_n(t)^{\phi(w)}
               D_\chi([\mu^{-\phi(w)}w]_n),\\
  D_\chi(a)&=\diag\big(e(\chi(\tau^j a))\big)_{0\le j<n},\\
  \cyc_n(t)e_j&=e_{j-1}\ (1\le j<n),\qquad
  \cyc_n(t)e_0=t e_{n-1}.
 \end{split}
\end{equation}
Here $e_j$ denotes the standard basis vector with index $j$.
The lift of the longitude bounds a lifted Seifert surface, so the
representation factors through $\pi_1 M_K$. We use characters of
prime-power order and the trivial character. These unitary systems
are acyclic over $\C(t)$ for nonzero such characters
\cite[\S4.1]{BCP2}. For $\chi=0$, adjoining $s$ with $s^n=t$
splits the system into ordinary cyclic systems with variables
$e(k/n)s$ for $0\le k<n$, which are acyclic over $\C(s)$.

Write $\Bl_n(K,\chi)$ for the twisted Blanchfield pairing of
$\rho_\chi$. It is a nonsingular Hermitian linking form on
$H_1(M_K;R^n_{\rho_\chi})$ with values in $\C(t)/R$. At $t=e(x)$
take the real angular parameter $h$ given by $t=e(x)\exp(\ii h)$.
After passage to local power series, a Hermitian linking form
diagonalizes into cyclic forms with values $a(h)/h^k$ on generators,
where $a(0)$ is real and nonzero. Add the signs of $a(0)$ for odd
$k$, with one overall sign convention chosen so that the ordinary
Blanchfield form of $K$ gives $j_K$. Denote this invariant by
$\J(\Bl)(x)$.

This is the local signature jump of a complex linking form, with
the half-jump normalization. The classification and Witt invariance
are given in \cite[\S\S2 and~5]{BCP1}, and the ordinary signature
comparison in \cite[Theorem~1.1(4) and Remark~3.3]{BCP2}.
For instance, an eigenvalue $a h^k+O(h^{k+1})$ of a Hermitian
presentation gives the same leading sign in its inverse and
changes signature precisely for odd $k$. It follows in particular
that $\J$ vanishes on metabolic forms and that
\begin{equation}\label{eq:parity}
 \J(\Bl)(x)\equiv \operatorname{length}_{(t-e(x))}
             (\text{underlying module of }\Bl)\pmod 2 .
\end{equation}
For a positive integer $a$, the substitution $t\mapsto e(y)t^a$
is finite free and preserves the involution. Twisted homology and
the linking form commute with this base change by flatness and
naturality of duality and the Bockstein. It replaces $\J(\Bl)(x)$
by $\J(\Bl)(ax+y)$ since the angular parameter changes by a positive
factor. We use the relative function
\[
       R_n(K,\chi)=\J(\Bl_n(K,\chi))-\J(\Bl_n(K,0)).
\]

\begin{proposition}\label{prop:slice}
If $K$ is locally flat slice, there is a deck-invariant subgroup
$N=N^\perp$ of $H_n(K)$ such that $R_n(K,\chi)=0$ for every
prime-power order character $\chi\in N$. For a signed connected
sum the finite linking form is the signed orthogonal sum and
$R_n$ is the signed sum of the relative functions of the restrictions.
\end{proposition}

\begin{proof}
The slice obstruction of Miller and Powell
\cite[\S6.2, Lemma~6.3 and Theorem~6.10]{MP}, in the form of
\cite[Theorem~4.7]{BCP2} or \cite[Theorem~4.2]{BCP3}, supplies a
single invariant metabolizer $P\subset A_n(K)$. The exterior of
a locally flat slice disc is a homology circle, so the solution
hypothesis in that obstruction holds with empty second homology
basis. Take $N$ to be the annihilator of $P$. Linking duality
identifies $P$ with $N$, compatibly with the contragredient deck
action, and gives $N=N^\perp$. For any nonzero $\chi\in N$ of order
$\ell^a$, the obstruction gives a metabolic pairing after possibly
enlarging the target to order $\ell^b$, $b\ge a$. The inclusion
sends $k$ to $\ell^{b-a}k$, leaving $e(k/\ell^a)$ unchanged.
Extension of scalars to $\C$ preserves a metabolizer.

For the zero character the splitting over $t=s^n$ is unitary, with
orthonormal columns $(1,z,\ldots,z^{n-1})^{\mathsf T}/\sqrt n$,
$z=e(k/n)s$. The ordinary jumps of a slice knot vanish. Thus the
local invariant of this orthogonal sum vanishes at every lift of
each point, which proves vanishing before substitution as well.

Branched covers respect connected sums. The Witt sum formula for
the twisted forms is \cite[Corollary~4.4]{BCP3}, also obtained by
the winding-one gluing argument below, including zero restrictions.
Passing to $-K$ reverses both the ambient and knot orientations.
The positive meridian is preserved, and reversal of the orientation
of the three-manifold negates both pairings.
\end{proof}

\subsection{A single cabling stage}
Regard $K=J_{p,q}$ as infection of $P=T_{p,q}$ along the unknotted
axis $\eta$ of linking number $p$. The longitude of the axis is
identified with a meridian of $J$ and the axis meridian with the
preferred longitude of $J$. When $n\mid p$, write $c=p/n$ and let
$\alpha_j$ be the values of the pattern character on the $n$ lifts
of the oriented axis, listed in deck order. With compatible choices
of sheets, write $\chi_P$ and $\chi_J$ for the restrictions of
$\chi$ to the respective summands whenever they occur.

\begin{proposition}\label{prop:glue}
If $n\nmid p$, there is an orthogonal decomposition with
\begin{align}
  A_n(K)&=A_n(P)\perp A_n(J),\label{eq:split}\\
  R_n(K,\chi)&=R_n(P,\chi_P)+S_p R_n(J,\chi_J).
                  \label{eq:glue1}
\end{align}
The deck actions in \eqref{eq:split} are $\tau_P$ and
$\tau_J^{p^{-1}\bmod n}$. If $n\mid p$, there is a deck-equivariant
linking isometry $A_n(K)\cong A_n(P)$ and
\begin{equation}\label{eq:glue2}
 R_n(K,\chi)(x)=R_n(P,\chi_P)(x)+
      \sum_{j=0}^{n-1}\bigl(j_J(cx+\alpha_j)-j_J(cx)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
We describe the homology identification of \cite[Lemma~4]{LitSat}
to specify the restrictions of the characters. Suppose first that
$n\nmid p$. The axis has a single lift $A$ in $Y=\Sigma_n(P)$.
Its class is deck invariant, hence zero since $\tau_P-1$ is
invertible. Put $X=Y\setminus\operatorname{int}\nu A$. The sequence
\[
 0\longrightarrow\Z\langle\mu_A\rangle\longrightarrow H_1(X;\Z)
       \longrightarrow H_1(Y;\Z)\longrightarrow0
\]
splits by intersection with a Seifert surface for $A$.
The torsion in $H_1(X;\Z)$ thus maps isomorphically to $A_n(P)$.

Let $Z$ be the connected cyclic $n$-fold cover of the exterior of $J$.
The lift of $\mu_J^n$ generates a free summand of $H_1(Z;\Z)$,
split off by dividing downstairs abelianization by $n$. Filling this
slope gives $\Sigma_n(J)$, identifying the torsion with $A_n(J)$.
The preferred longitude bounds a lifted Seifert surface in $Z$.
Gluing kills $\mu_A$ and identifies the lift of $\mu_J^n$ with a
parallel of $A$, homologous in $X$ to a multiple of $\mu_A$.
Mayer--Vietoris therefore leaves the two torsion summands.
Each torsion cycle and a chain bounding a multiple can be taken
in the interior of its own piece. This proves orthogonality and
preservation of the linking forms. On the companion summand,
with inclusion $\iota$, the meridian of $J$ gives
\begin{equation}\label{eq:deck}
                    \tau_K^p\iota(v)=\iota(\tau_Jv).
\end{equation}

We now identify the entire restricted coefficient system.
The meridian of $J$ acts as $\cyc_n(t)^pD_\chi(a)$ for a based
class $a=[\mu_K^{-p}\eta]_n$. This monomial matrix has a single
cycle and its product of weights is $t^p$, since
$\sum_{i=0}^{n-1}\tau_K^i a=0$. In the basis ordered by $pj\bmod n$,
rescale successive vectors by unit monomials to make the first
$n-1$ weights one. The last is $t^p$. For a companion commutator
of class $v$ the diagonal entry at $j$ is
\[
            e(\chi(\tau_K^{pj}\iota(v)))=e(\chi_J(\tau_J^j v))
\]
by \eqref{eq:deck}. The meridian and the commutator subgroup
generate the companion group. Thus the restriction is unitarily
equivalent to \eqref{eq:rep} for $J$ with $t$ replaced by $t^p$.
In particular any phase of the based meridian has disappeared in
the product around the cycle.

If $n\mid p$, the $n$ lifts of the axis are replaced by ordinary
knot exteriors. They have the same boundary homology maps as the
removed solid tori. Meridional discs of a chain bounding a multiple
of a cycle can be replaced by Seifert surfaces. This proves the
claimed linking isometry, compatibly with the deck permutation.
The companion commutator classes now vanish in the cover homology.
The meridian acts diagonally with entries $e(\alpha_j)t^c$, so
the restriction splits into ordinary systems with these variables.

In both cases the pattern restriction is the representation of
$\chi_P$, as is seen by filling the axis meridian and projecting
the lifted classes to the pattern summand
\cite[\S4.5]{BCP2}. To apply the satellite gluing theorem
\cite[Theorem~3.11 and Corollary~3.15]{BCP2}, the axis meridian
must act trivially and $I-\rho_\chi(\eta)$ must be invertible over
$\C(t)$. The first condition holds because the companion longitude
bounds a surface in the infinite cyclic cover of the companion.
For the second, the determinant is $1-t^p$ in the one-cycle case
and $\prod_j(1-e(\alpha_j)t^c)$ in the diagonal case. The systems
are unitary and acyclic over the fraction field by the descriptions
above. The gluing theorem gives the sum of the two Witt classes.
Taking local signatures and subtracting the zero-character case
gives \eqref{eq:glue1} and \eqref{eq:glue2}.
\end{proof}

\section{The local calculation for a torus knot}\label{sec:torus}

Order the parameters of a positive torus knot so that $A=nc$ and
$\gcd(A,B)=1$. We allow either $A<B$ or $A>B$. In the presentation
\[
       \langle x,y\mid x^A=y^B\rangle,\qquad
       \mu=x^s y^b,\qquad Bs+Ab=1,\quad -B<b<0<s<A,
\]
the abelianizations of $x,y$ are $B,A$, respectively. The core $y$
is the axis for cabling with winding $A$. We reserve $\theta$ for
the angular variable in this section.

\begin{lemma}\label{lem:axis}
The values on the lifts of $y$ identify $H_n(T_{A,B})$ with
\[
       \AUG_n(B)=\{(\alpha_j)_{0\le j<n}\in C_B^n:
                              \textstyle\sum_j\alpha_j=0\}.
\]
The deck generator acts by a cyclic permutation. In a unitary basis
the matrices of $x,y$ are
\begin{equation}\label{eq:XY}
       X=\cyc_n(t)^B,\qquad Y=t^c\diag(e(\alpha_j)).
\end{equation}
\end{lemma}

\begin{proof}
Rewriting the group in the $n$-fold exterior cover gives generators
$a=x^n$ and the $n$ conjugates $y_j=x^j yx^{-j}$, with relations
$a^c=y_j^B$. Here $\gcd(B,n)=1$, so the powers of $x$ run through
all sheets. In the abelianization write
\[
     a=Bz,\qquad y_j=cz+v_j,\qquad v_0=0,\qquad Bv_j=0 .
\]
Indeed $ca=By_0$ gives the infinite cyclic summand generated by $z$,
and the $n-1$ differences $v_j$ freely generate copies of $\Z/B$.
Since $s$ is a unit modulo $n$,
\[
        [\mu^n]=s a+b\sum_j y_j=z+b\sum_jv_j.
\]
Branched filling kills this primitive free generator. The lifts of
the axis have classes $v_j-cb\sum_i v_i$ in the quotient.
Their sum is zero because $ncb\equiv1\bmod B$, and their
differences generate the full group. Its order $B^{n-1}$ shows that
these are exactly the character coordinates asserted above.

Relabel the lifts in deck order. Since filling kills $\mu^n$,
$[\mu^{-A}y]_n$ is the class of the chosen lift of $y$.
Equation~\eqref{eq:rep} therefore gives the diagonal matrix $Y$. The matrix of $x$ differs from $\cyc_n(t)^B$
by diagonal phases with product one. Since it has a single cycle,
a diagonal unitary change removes these phases without altering $Y$.
\end{proof}

\begin{proposition}\label{prop:local}
For $\alpha\in\AUG_n(B)$ write $R_\alpha=R_n(T_{A,B},\alpha)$.
For torus knots this is defined for every character, by the
acyclicity established in Appendix~\ref{app:fox}.
For $\theta\ne0$ in $\T$ one has
\begin{equation}\label{eq:local}
 R_\alpha(\theta)=
 \sum_{j=0}^{n-1}\bigl(g_{A,B}(c\theta+\alpha_j)-g_{A,B}(c\theta)\bigr).
\end{equation}
If $\alpha$ has exactly two nonzero coordinates, this also holds
at $\theta=0$. For an arbitrary nonzero $\alpha$, the length of the
twisted module at $t=1$ is $n-2-\#\{j:\alpha_j=0\}$.
\end{proposition}

The case $c>1$ arises whenever we use a proper prime divisor of
the winding. We give the cellular calculation in
Appendix~\ref{app:fox}, including the choice of peripheral curves.
Here we pass from the resulting matrix to the relative signatures.
The proof keeps track of points at which one or more diagonal
entries of $Y$ equal one.

\begin{proof}
Set $M=X^sY^b$, $U_0=X^{-s}$ and $V=Y^{-b}$.
For $t=e(\theta)\ne1$ we have $VU_0=M^{-1}$, a monomial cycle
of product $t^{-1}$. Lemma~\ref{lem:matrix} shows that the local
module vanishes off $C_{cB}$ and that on this set the local
signature is
\begin{equation}\label{eq:inertia}
   -\sgn(\ii H),\qquad
   H=(I-U_0)(I-VU_0)^{-1}(I-V).
\end{equation}
Here the signature is the number of positive eigenvalues minus the
number of negative ones. Each $\alpha_j$ belongs to $C_B$, so
the right side of \eqref{eq:local} also vanishes off $C_{cB}$.

Fix $0\ne\theta\in C_{cB}$. Choose real lifts $\widetilde\alpha_j$
with sum zero, and join the trivial phases to the prescribed phases
by the diagonal matrices
\[
       V_r=\diag(e(\beta_j(r))),\qquad
       \beta_j(r)=-b(c\theta+r\widetilde\alpha_j),\qquad 0\le r\le1.
\]
The cycle product of $V_r U_0$ stays equal to $t^{-1}$, so the
inverse in \eqref{eq:inertia} exists throughout. Write $H_r$ for
the corresponding matrix. It is skew-Hermitian. Indeed, when both
outside factors are invertible,
\[
     H_r^{-1}=(I-V_r)^{-1}+(I-U_0)^{-1}-I
\]
is skew-Hermitian by unitarity. The general identity follows by
continuity in the two unitary matrices. Moreover,
\begin{equation}\label{eq:kernel}
             \ker H_r=\ker(I-U_0)\oplus\ker(I-V_r).
\end{equation}
To see this, $H_rw=0$ means $(I-V_r)w=(I-V_rU_0)v$ for some
$v$ fixed by $U_0$. The right side then equals $(I-V_r)v$.
A common fixed vector would be fixed by $V_rU_0$.

Quotient out the fixed kernel consisting of $\ker(I-U_0)$ and the
coordinate lines on which $V_r$ is identically one. The only
remaining singularities are isolated crossings at integers of the
nonconstant $\beta_j$. At such a crossing $r_0$, the extra kernel
is represented by the corresponding $e_j$ by \eqref{eq:kernel}.
For these indices,
\[
 e_j^*(I-U_0)=e_j^*(I-V_{r_0}U_0),\qquad
 e_j^*(\ii H_r)'_{r=r_0}e_k=2\pi\beta'_k(r_0)\delta_{jk}.
\]
The second identity follows by differentiating the last factor of
$H_r$, since $(I-V_{r_0})e_k=0$. The derivative vanishes against
the fixed kernel, so this computes the form on the quotient.

The crossing form is nonsingular. Splitting off the invertible
part by a Schur complement leaves the crossing form times $r-r_0$
up to second order. Thus an increasing crossing contributes $2$ to
the change of $\sgn(\ii H_r)$, a decreasing one contributes $-2$,
and an endpoint contributes half as much. This computation includes
simultaneous crossings. For an affine function $\beta$ the signed
count, with endpoints counted by halves, is
\[
   \beta(1)-\beta(0)-\BB(\beta(1))+\BB(\beta(0)).
\]
Since $\sum_j\beta_j$ is constant, \eqref{eq:inertia} gives
$R_\alpha(\theta)=2\sum_j(\BB(\beta_j(1))-\BB(\beta_j(0)))$.
Oddness of $\BB$ and $Ab\equiv1\bmod B$ give \eqref{eq:local}.

At $t=1$ use the length computation in Lemma~\ref{lem:one}.
For two nonzero phases it gives length zero. The trivial character
also has length zero, and the two phases sum to zero in $\T$, so
their sawtooth values cancel. This proves the remaining assertions.
\end{proof}

\begin{corollary}\label{cor:parity}
Let $\ell\mid B$ be prime, let $\alpha$ have $\ell$-power order,
and write $C_{\ell^\infty}=\bigcup_{h\ge1}C_{\ell^h}$.
On $C_{\ell^\infty}$,
\begin{equation}\label{eq:primary-parity}
 R_\alpha(\theta)\equiv
    \sum_j \ind_{\{\theta=-c^{-1}\alpha_j\}}
        -n\ind_{\{\theta=0\}}\pmod 2 .
\end{equation}
Here $c^{-1}$ denotes the inverse of multiplication by $c$ on this
group.
\end{corollary}

\begin{proof}
At a nonzero point with $c\theta\in C_B$, use
\[
    g_{A,B}(y)\equiv -2by+1-\ind_{\{y=0\}}\pmod{2\Z}
                         \qquad (y\in C_B).
\]
In \eqref{eq:local} the linear terms cancel modulo $2\Z$ since
$\sum_j\alpha_j=0$ in $\T$. If $c\theta\notin C_B$, both sides
vanish. At zero, \eqref{eq:parity} and the length in
Proposition~\ref{prop:local} give the formula for nonzero $\alpha$.
For the trivial character both sides vanish identically.
\end{proof}

\section{The contributions of the cabling stages}\label{sec:blocks}

For a word \eqref{eq:word} let $b_0$ be the largest $j$ for which
$n\mid p_j$, or $0$ if there is no such $j$. Put
$T_j=\prod_{k>j}p_k$. We read the word from the outside in, starting
at $r$. By a \emph{block} we mean the character group of a torus
pattern retained in this procedure. The following table specifies
its parameters $(A,B)$ and a knot $J$ whose ordinary jumps occur
in the same contribution.
\[
\begin{array}{c|c|c|c}
 \text{stage}& A&B&J\\ \hline
 j>b_0,\ n\mid q_j & q_j &p_j & U\\
 j=b_0>0            & p_j &q_j & K_{j-1}
\end{array}
\]
In the first row the companion cover is accounted for at the
subsequent stages of the procedure. In the second row the procedure
stops. For each row put
\begin{equation}\label{eq:block-notation}
       T=T_j,\qquad c=A/n,\qquad u=Tc,\qquad L=uB .
\end{equation}

\begin{proposition}\label{prop:blocks}
There is an orthogonal splitting of $H_n(K)$ into the blocks
$\AUG_n(B)$ of the table. On each block the global deck generator
cycles the $n$ coordinates, with speed $T^{-1}\bmod n$ relative
to the local generator. For a prime-power order character the
function $R_n(K,\chi)$ is the sum, over the blocks, of
\begin{equation}\label{eq:block}
  \mathcal R_\alpha(x)=R_\alpha(Tx)+
        \sum_{j=0}^{n-1}\bigl(j_J(ux+\alpha_j)-j_J(ux)\bigr),
\end{equation}
where $\alpha$ is the restriction to the block.
\end{proposition}

\begin{proof}
When $n$ divides neither $p_j$ nor $q_j$, the torus pattern has
trivial cover homology. Indeed the order of this group is the
absolute product of the Alexander polynomial at the nontrivial
$n$th roots. For the torus polynomial
\[
          \frac{(1-t^{p_jq_j})(1-t)}{(1-t^{p_j})(1-t^{q_j})}
\]
the product is one, since all three exponents $p_j,q_j,p_jq_j$
permute these roots. Equivalently the product is the determinant
of a Seifert matrix presentation on the nontrivial cyclic
eigenspaces, the trivial eigenspace contributing a unit.
If $n\mid q_j$, interchanging the two complex coordinates of $S^3$
identifies the oriented torus knot with $T_{q_j,p_j}$, preserving
the positive meridian. The winding used on its companion is still
$p_j$. Thus \eqref{eq:glue1} retains just the first-row blocks
until \eqref{eq:glue2} applies or the unknot is reached.
Lemma~\ref{lem:axis} identifies their characters. The substitutions
in \eqref{eq:glue1} multiply to $T$, and the inverse deck exponents
in \eqref{eq:deck} multiply to $T^{-1}$ modulo $n$. This gives the
claimed action and \eqref{eq:block}.
\end{proof}

\begin{example}
Consider $(T_{2,3})_{3,20}$, for which $20>3\cdot 2\cdot 3$.
The double cover has an outer block with $(A,B)=(20,3)$ and
an inner block with $(A,B)=(2,3)$ and $T=3$. Both character groups
have order three. Their contributions differ in a useful way.
The inner one is invariant under $x\mapsto x+1/3$ because of the
factor $T$. The next section uses this distinction when other
summands of a relation have different windings.
\end{example}

\subsection{Two-coordinate characters}
Fix a character prime $\ell$ and keep the $\ell$-primary part of
each block. With $d=\ell^{v_\ell(B)}$ this is $\AUG_n(d)$.
We omit trivial groups. In particular $\ell\ne n$ and $\ell\nmid c$.
Call a block \emph{visible at $\ell$} if $\ell\nmid T$. Otherwise
\eqref{eq:block} is invariant under translation by $1/\ell$.
On a visible block use normalized coordinates
\begin{equation}\label{eq:normal}
        h_j=u^{-1}\alpha_j\in C_d,\qquad \sum_jh_j=0 .
\end{equation}
The inverse is well defined since $\ell\nmid u$. Define
\[
 F=S_u(g_{A,B}+j_J),\qquad
 (\mathcal D_y f)(x)=f(x+y)+f(x-y)-2f(x).
\]

\begin{lemma}\label{lem:two}
If the normalized coordinates are a permutation of
$(y,-y,0,\ldots,0)$ with $y\in C_d$, then
\[
                          \mathcal R_\alpha=\mathcal D_y F.
\]
\end{lemma}

\begin{proof}
For $y\ne0$ the two nonzero raw phases in \eqref{eq:normal} are $uy$ and $-uy$.
Proposition~\ref{prop:local} applies even when $Tx=0$ and even if
$y$ has order two, since exactly two entries are nonzero.
Substitution in \eqref{eq:block} gives the formula. For $y=0$
it follows from the definition of the relative function.
\end{proof}

\section{Characters supported on a pair of stages}\label{sec:pairs}

Consider a signed connected sum of algebraic knots which is locally
flat slice. Fix $n$ and $\ell$, and index the nontrivial
$\ell$-primary blocks of all summands by $i$. Give each block the
sign $\vp_i$ of its summand. Write $H=\bigoplus_i\AUG_n(d_i)$,
where $d_i$ is the full $\ell$-part of $B_i$.
The $\ell$-primary part $N$ of the subgroup in
Proposition~\ref{prop:slice} is invariant under the deck group and
self-annihilating in $H$. In particular
\begin{equation}\label{eq:vanish}
        |N|^2=|H|,\qquad
        \sum_i\vp_i\mathcal R_{\alpha_i}(x)=0
                \quad(\alpha\in N,\ x\in\T).
\end{equation}

\begin{proposition}\label{prop:pair}
Every visible block with $d_i>2$ has a distinct visible partner
with $d_{i'}=d_i=d$. There are a permutation $\Pi$ of the $n$
coordinates and a unit $a$ modulo $d$ such that, in normalized
coordinates, $N$ contains
\[
             (z,a\Pi z)\qquad(z\in\AUG_n(d))
\]
on these two blocks with all other coordinates zero.
\end{proposition}

The proof has two parts. First we determine what a repeated orbit of
coordinate homomorphisms implies about the size of a projection of
$N$. We then use \eqref{eq:vanish} to rule out an orbit occurring
only once. The use of the whole orbit allows us to treat blocks on
which the deck generator acts at different speeds.

\subsection{Counting deck orbits}

Let $V$ be a sum of visible blocks, $W$ its orthogonal complement,
$P$ the projection of $N$ to $V$, and $K=N\cap W$. The normalized
coordinates restrict to homomorphisms $h_{ij}:P\to C_{d_i}$.
Let $D$ be the largest $d_i$ in $V$ and view all these homomorphisms
as taking values in $C_D$. Let $\Gamma$ be a subgroup of
$(\Z/D)^\times$ of order prime to $n$. It acts by multiplication
on $\Hom(P,C_D)$. For a homomorphism $h$ write $[h]$ for its
$\Gamma$-orbit.

\begin{lemma}\label{lem:orbits}
Suppose that each nonzero class $[h_{ij}]$ occurs at least twice
among the coordinates in $V$. Then the blocks in $V$ split into
pairs as in Proposition~\ref{prop:pair}, with the unit in $\Gamma$
reduced to the common modulus of the pair. Moreover $N=P\oplus K$
inside $V\oplus W$, and $K=K^{\perp_W}$.
\end{lemma}

\begin{proof}
Pullback by the deck generator gives an operator $\sigma$ on
$\Hom(P,C_D)$, since $P$ is deck invariant. In a given block it
cycles the coordinates. Thus a block either vanishes on $P$ or
has $n$ nonzero coordinates. In the latter case their classes are
distinct. Indeed, if $\sigma^k h=a h$ for $0<k<n$ and $a\in\Gamma$,
then $a^n h=h$. As the order of $a$ is prime to $n$, also $ah=h$.
Since $n$ is prime, $\sigma h=h$. All coordinates in that block
would then be equal, forcing $nh=0$ by augmentation. This is
impossible for nonzero $h$ since $\ell\ne n$.

Consequently each nonzero block supplies a full orbit of $n$ classes
under $\sigma$. Blocks sharing one class supply the same orbit.
If $h'=ah$ for two representatives, then
$\sigma^k h'=a\sigma^k h$ for every $k$. Thus one block determines
every other block of its orbit by permutation and a single scalar
on the entire block.

Group the nonzero blocks by these orbits and let $I$ range over
the resulting sets of indices. By hypothesis $|I|\ge2$. In each
$I$ select a block of smallest modulus $d(I)$. Projection onto
these selected blocks is injective on $P$, so
\begin{equation}\label{eq:count}
      |P|\le \prod_I d(I)^{n-1}
       \le \prod_I\left(\prod_{i\in I}d_i^{n-1}\right)^{1/2}
       \le |V|^{1/2}.
\end{equation}
On the other hand $K$ is isotropic in $W$, whence
\[
                    |P|=|N|/|K|\ge |V|^{1/2}.
\]
Equality in \eqref{eq:count} forces every block to be nonzero on $P$, each orbit to
occur on exactly two blocks of equal modulus, and the projection
to the selected blocks to be surjective. In particular the vectors
on different pairs can be specified independently.

Finally $|K|^2=|W|$, so $K=K^{\perp_W}$. If $(v,w)\in N$ then
$w$ pairs trivially with $K$, hence $w\in K$. Subtracting $(0,w)$
shows that $(v,0)\in N$. This lifts each of the paired subgroups
of $P$ with zero coordinates on $W$.
\end{proof}

\subsection{Odd character primes}
Let $\ell$ be odd and take $V$ to be the sum of all visible blocks.
We may assume $V\ne0$. Choose a faithful multiplicative character
$\psi:C_D\to\overline{\F}_2^\times$, which exists since $D$ is
odd. Reduce \eqref{eq:vanish} modulo two, multiply by $\psi(x)$,
and sum over $x\in C_D$. Each block outside $V$ contributes zero,
since translating by $1/\ell$ fixes its function and multiplies the
weight by a nontrivial scalar.

In a visible block, the ordinary jumps in \eqref{eq:block} vanish
on $C_D$, since all their arguments have $\ell$-power order or
are zero. As $T_i$ is invertible on $C_D$,
Equation~\eqref{eq:primary-parity} puts a mass at each $-h_{ij}$ and
subtracts $n$ masses at zero. We obtain, as an identity on $P$,
\[
               \sum_{i\in V}\sum_{j=0}^{n-1}
                    \psi(-h_{ij})=\sum_{i\in V}n
                           \quad\text{in }\overline{\F}_2 .
\]
Here and below $i\in V$ means that block $i$ occurs in $V$.
Distinct homomorphisms give distinct characters by faithfulness.
These characters are linearly independent by orthogonality, since
$|P|$ is odd. Every nonzero homomorphism therefore occurs an even
number of times. Lemma~\ref{lem:orbits} applies with $\Gamma=\{1\}$.

\subsection{The character prime two}
We may suppose that some visible modulus is at least four.
Then $n$ is odd. Take $D$ maximal among the visible moduli
and let $V$ consist of the visible blocks of modulus $D$.
Put $\zeta=e(1/D)$ and $s=1+D/2$ modulo $D$, so that $s^2=1$.
We will use $\Gamma=\{1,s\}$.

Evaluate \eqref{eq:vanish} at $x=v/D$ for odd $v$ modulo $D$ and
sum with weight $\zeta^v$. If $T_i$ is even, the terms for $v$
and $v+D/2$ cancel. If $T_i$ is odd but $d_i<D$, the point
$v/D$ lies outside $C_{u_iB_i}$ and $T_i v/D\ne0$ in $\T$.
Thus the torus contribution vanishes by \eqref{eq:local}.
All ordinary jumps vanish at these arguments as before.

For $i\in V$ write $h_{ij}=l_{ij}/D$ with
$l_{ij}:P\to\Z/D$. In \eqref{eq:local}, the term depending on the
$j$th phase is
\[
      -2\BB\left(\frac{r_i(v+l_{ij})}{D}\right),\qquad
        r_i=T_i n^{-1}\pmod D ,
\]
because $A_i^{-1}u_i\equiv T_i n^{-1}\bmod D$.
Set $a_i=r_i^{-1}$. By \eqref{eq:cot} and
$\ind_{\{v\ {\rm odd}\}}=(1-\zeta^{(D/2)v})/2$,
\[
 \sum_{v\ {\rm odd}}\BB\left(\frac{r_i(v+l)}D\right)\zeta^v
       =-\frac{\ii}{4}\bigl(c_D(a_i)\zeta^{-l}
                          -c_D(sa_i)\zeta^{-sl}\bigr).
\]
Writing $\chi_h=e(-h)$ for the complex character associated to
$h:P\to C_D$, we conclude that
\begin{equation}\label{eq:two}
 \sum_{i\in V}\vp_i\sum_j
    \bigl(c_D(a_i)\chi_{h_{ij}}-c_D(sa_i)\chi_{s h_{ij}}\bigr)
                  \quad\text{is constant on }P .
\end{equation}

Suppose a nonzero class $\{h,sh\}$ occurred at just one coordinate,
whose value we denote by $h$. If $sh\ne h$, the coefficient of
$\chi_h$ in \eqref{eq:two} would be $\vp_i c_D(a_i)\ne0$, since
$a_i$ is odd and $D\ge4$. If $sh=h$, the coefficient would be
$\vp_i(c_D(a_i)-c_D(sa_i))$, again nonzero since
$sa_i\equiv a_i+D/2\bmod D$. Either contradicts linear independence
of the complex characters of $P$. This also covers $D=4$, when
$s=-1$ modulo $D$.

Lemma~\ref{lem:orbits} splits off all the pairs in $V$. The
remaining group $K$ is deck invariant and self-annihilating in $W$.
For its characters the removed contributions vanish identically,
so \eqref{eq:vanish} holds on the remaining blocks. Repeating in
decreasing order of the visible moduli proves
Proposition~\ref{prop:pair} down to $D=4$. No assertion about
visible blocks with $d_i=2$ is needed.

\section{Identification of the two summands}\label{sec:final}

We first extract the information common to the two blocks of a
pair. Use primes on the symbols of \eqref{eq:block-notation} to
denote the second block. The signs $\vp,\vp'$ are those of the
summands containing them.

\begin{lemma}\label{lem:grid}
For a pair in Proposition~\ref{prop:pair} the function
$G=\vp F+\vp' F'$ is $C_d$-invariant and $L=L'$.
\end{lemma}

\begin{proof}
For each $y\in C_d$ take the normalized coordinates
$(y,-y,0,\ldots,0)$ on the first block. On the second they are a
permutation of $(ay,-ay,0,\ldots,0)$ with the same unit $a$ for
all $y$. Since all other coordinates can be taken zero,
Lemma~\ref{lem:two} gives
\[
              \vp\mathcal D_y F+\vp'\mathcal D_{ay} F'=0.
\]
As $y$ varies, $ay$ runs through $C_d$ once. Summing the equations
and dividing by $2d$ gives
\begin{equation}\label{eq:mean}
                G(x)=\frac1d\sum_{y\in C_d}G(x+y).
\end{equation}
The right side is constant on each coset of $C_d$.

By \eqref{eq:g}, the torus parts of $F,F'$ are supported on $C_L,C_{L'}$,
respectively, and their companion parts have integral values.
Suppose $L>L'$. The coset $1/L+C_d$ lies in $C_L$ and misses
$C_{L'}$, since both subgroups contain $C_d$ and $1/L\notin C_{L'}$.
On this coset the change in $G$ under translation by $1/d$ is
\[
          G(x+1/d)-G(x)\equiv
               -\frac{2\vp\bar A u}{d}\pmod{\Z},
              \qquad A\bar A\equiv1\bmod B .
\]
Indeed $-2\BB(z)\equiv-2z\bmod\Z$ even at integers.
Since $d\mid B$, both $\bar A$ and $u$ are units modulo $d$.
The increment is nonzero modulo $\Z$ because $d>2$, contradicting
\eqref{eq:mean}. Interchanging the blocks rules out $L'>L$.
\end{proof}

\begin{lemma}\label{lem:max}
For a nontrivial word \eqref{eq:word},
\[
        M(K)>m(K)^2,\qquad
        M(K)>T_j^2p_jq_j\quad(j<r).
\]
If $K=P_{p,q}$, there is a prime $\ell\mid q$ with
$d=\ell^{v_\ell(q)}>2$ and $d\nmid m(P)$.
\end{lemma}

\begin{proof}
At the first stage $p_1q_1>p_1^2$. Each further product satisfies
$p_{j+1}q_{j+1}>p_{j+1}^2p_jq_j$ by \eqref{eq:growth}.
This gives both inequalities. In particular $q>2m(P)$, also
when $P=U$ since then $q>p\ge2$. If every full prime-power factor
of $q$ greater than two divided $m(P)$, their product would divide
$m(P)$ and $q$ would divide $2m(P)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Expand the coefficients of a nonzero relation into signed copies
and cancel equal knots of opposite signs. Among the remaining
summands choose $K=P_{p,q}$ with $M(K)=pq$ maximal. Choose a prime
$n\mid p$ and take $\ell,d$ from Lemma~\ref{lem:max}. In the
$n$-fold cover the outer stage of $K$ gives a visible block with
\[
             A=p,\qquad B=q,\qquad T=1,\qquad L=pq/n .
\]
Proposition~\ref{prop:pair} supplies a partner. By
Lemma~\ref{lem:grid} it has the same $L$. If it came from a
proper inner stage $j$ of a summand $K'$, then
\[
            nL'=T'_j p'_j q'_j<M(K')\le M(K)=nL
\]
by Lemma~\ref{lem:max}. Thus the partner is also outermost.

For any outer block under consideration, $u=A/n$ and $d\mid B$.
The first positive index with nonzero Fourier coefficient of
$F=S_u(g_{A,B}+j_J)$ is exactly $u$. Indeed \eqref{eq:lift}
gives vanishing below $u$ and
\begin{equation}\label{eq:lead}
            \widehat F(u)=\ii u\bigl(\cot(\pi A/B)-\gamma(J)\bigr).
\end{equation}
For the second row of the table in Section~\ref{sec:blocks} this
is nonzero by Lemma~\ref{lem:first}. In the first row $J=U$,
and vanishing would imply $B\mid 2A$, impossible since
$\gcd(A,B)=1$ and $B\ge d>2$.

Both $u$ and $u'$ are units modulo $d$. If they differed, the
smaller index would give a nonzero coefficient of $\vp F+\vp' F'$
at an index not divisible by $d$, contrary to Lemma~\ref{lem:grid}.
Hence $u=u'$ and $A=A'$. Since $uB=u'B'$, we also have $B=B'$.
In particular $A'=p<q=B'$, whereas the first row of the table has
$A'>B'$. The partner must therefore be the last stage of a knot
$Q_{p,q}$.

At the common index $u$, the imaginary parts of the two
coefficients in \eqref{eq:lead} have the same nonzero sign.
If both companions are trivial the coefficients agree. Otherwise
$q>pM(J)$ for each nontrivial companion $J$, and
$\cot(\pi p/q)$ is positive and strictly greater than both
$\gamma(P)$ and $\gamma(Q)$. Vanishing of the signed sum at $u$
forces $\vp'=-\vp$.

The identical torus terms now cancel in \eqref{eq:mean}, so
$S_u(j_P-j_Q)$ is $C_d$-invariant. By \eqref{eq:lift} and
$\gcd(u,d)=1$, the difference $j_P-j_Q$ itself is $C_d$-invariant.
We chose $d\nmid m(P)$. Proposition~\ref{prop:recover} gives $P=Q$,
contradicting the cancellation of all equal knots with opposite
signs. This proves the topological assertion and hence the smooth one.
\end{proof}

\begin{example}
Return to \eqref{eq:example}. In a positive multiple of this sum
we can choose $D_{15}$ and take $n=2$ and $d=5$. Only $D_{15}$
and $T_{2,15}$ contribute to the $5$-primary group. All four
knot types have last winding two, so there are no inner blocks.
A partner of opposite sign for $D_{15}$ would have to be
$T_{2,15}$. After the torus terms cancel, \eqref{eq:mean} would
make $j_{T_{2,3}}$ invariant under translation by $1/5$. Its
first coefficient is $-\ii\cot(\pi/6)$, a contradiction.
\end{example}

\clearpage
\appendix
\section{The twisted form of a torus knot}\label{app:fox}

We give the calculation used in Proposition~\ref{prop:local}.
The presentation and identity among relations are those of
Yanagida \cite[\S3 and Theorem~3.2]{Yan}. We obtain the identity
from the peripheral torus and use the cellular diagonal before
specializing the representation. This allows the dimension $n$ to
be a proper divisor of $A$. The only local inverse used to generate
the cocycles away from $1$ will be that of $I-M$.

\subsection{The filling cell}
Use the notation of Section~\ref{sec:torus} and put $N_0=AB$.
Let $R_1,R_2$ denote formal oriented relator discs with boundary
words
\[
              r_1=x^A y^{-B},\qquad
              r_2=\mu^{-N_0}y^B,\qquad \mu=x^s y^b.
\]
A conjugate $wR_iw^{-1}$ denotes the disc joined to the basepoint
by the path $w$. Write $\partial$ for replacement of these symbols
by their boundary words, followed by free reduction.

\begin{lemma}\label{lem:cell}
The presentation complex of $r_1,r_2$ with one three-cell attached
by the identity
\begin{equation}\label{eq:sphere}
 (x^sR_1^{-1}x^{-s})R_1
       (\mu^{N_0}R_2\mu^{-N_0})
       (\mu^{N_0+1}R_2^{-1}\mu^{-N_0-1})
\end{equation}
is homotopy equivalent to zero surgery on $T_{A,B}$, with the
indicated meridian. The three-cell gives the fundamental class up
to a single orientation sign.
\end{lemma}

\begin{proof}
On the Heegaard torus in $S^3\subset\C^2$ take the knot of angular
slope $(A,B)$. The two solid tori indented along the knot retract
onto their cores $x,y$, and their intersection is an annulus whose
core goes to $x^A$ and $y^B$. The exterior is therefore modeled by
the double mapping cylinder of the circle maps of degrees $A,B$.
Collapsing its joining interval gives the presentation complex
$P$ of $r_1$. The universal cover of the double mapping cylinder
is a tree of lines joined by strips, with both edge maps
homeomorphisms on the lifted lines. Thus $P$ is aspherical.

A curve of slope $(s,-b)$ on the torus meets the knot once since
$Ab+Bs=1$. Cut out the short segment through the intersection.
Close the two semicircles of a normal meridian by the remaining
arc, traversed in opposite directions. The resulting loops have
degrees $s$ in the first solid torus and $b$ in the second.
This gives the meridian word $x^s y^b$, of linking number
$Bs+Ab=1$. The annulus core $y^B$ is a parallel of longitudinal
degree one and linking number $N_0$. Thus the preferred longitude
is $\lambda=\mu^{-N_0}y^B$.

Give the boundary torus edges $a,z$ representing $\lambda,\mu$ and
one face with word $[a,z]$, where $[v,w]=vwv^{-1}w^{-1}$. Set
$F_0=(x^sR_1^{-1}x^{-s})R_1$. In the free group,
\[
   \partial F_0=[x^s,y^B],\qquad
   \mu^{N_0}[\lambda,\mu]\mu^{-N_0}
           =[y^B,\mu]=[y^B,x^s].
\]
Hence the torus face maps to the disc
$D=\mu^{-N_0}F_0^{-1}\mu^{N_0}$ in $P$, with the free reductions
realized in the one-skeleton. This represents the actual peripheral
map. Indeed the two edge loops have the prescribed based classes
and any two fillings of their commutator are homotopic relative
to the boundary since $\pi_2(P)=0$.

The filling solid torus $D^2_a\times S^1_z$ has two cells relative
to its boundary. Its meridional disc is $R_2$. The boundary of its
three-cell consists of the side annulus and the two caps, one
transported along $z$. With opposite orientations on the caps the
resulting identity is $D^{-1}R_2(\mu R_2^{-1}\mu^{-1})$.
Conjugating the entire identity by $\mu^{N_0}$ amounts to choosing
a lift of the three-cell and gives \eqref{eq:sphere}. Since the
boundary inclusions are cofibrations, this replacement of the
exterior and its peripheral map preserves the homotopy type of
the filling. The two appearances of each relator in the three-cell
have opposite signs, so its ordinary boundary vanishes. It generates
the top homology.
\end{proof}

\subsection{Cochains and the cellular diagonal}
Use left cellular chains in the universal cover and column cochains.
For a Laurent matrix $Z$ write $Z^*$ for the conjugate transpose
with $t$ inverted. Set
\[
   M=X^sY^b,\qquad \lambda_0=t^{cB},\qquad
   X^A=Y^B=M^{N_0}=\lambda_0 I,\qquad M^n=tI .
\]
The last identity holds because $M$ is a monomial cycle, with
product $t$ by \eqref{eq:XY} and $Bs+Ab=1$.
For an integer $k$, let $S_k[Z]$ be the Laurent polynomial
$(1-z^k)/(1-z)$ evaluated at $Z$, so no matrix inversion is
implicit. Write $P_i(w)$ for the Fox derivative with respect to
$i=x,y$ evaluated at the representation. Our convention is
$P_i(vw)=P_i(v)+\rho(v)P_i(w)$.

With the cells in the order above, the coboundaries have the form
\begin{equation}\label{eq:complex}
 \begin{aligned}
 d^0&=\binom{X-I}{Y-I},\\
 d^1&=\begin{pmatrix}
 S_A[X]&-S_B[Y]\\
 -\lambda_0^{-1} S_{N_0}[M] S_s[X]&
 \lambda_0^{-1}\bigl(S_B[Y]-S_{N_0}[M] X^s S_b[Y]\bigr)
 \end{pmatrix},\\
 d^2&=\begin{pmatrix}I-X^s&\lambda_0(I-M)\end{pmatrix}.
 \end{aligned}
\end{equation}
Indeed $d^1$ is the Fox matrix of $r_1,r_2$, using
$P_x(\mu)=S_s[X]$ and $P_y(\mu)=X^s S_b[Y]$. The coefficients
of $R_1,R_2$ in \eqref{eq:sphere} give $d^2$.
For every phase vector the complex is exact over $\C(t)$.
Indeed $Y-I$ and $I-M$ are invertible there, so the outer maps
have rank $n$. The middle map has rank at least $n$ since
$S_A[X](I-X)=(1-\lambda_0)I$, and at most $n$ since $d^2d^1=0$.

For a degree-one cochain $w$ and a degree-two cochain $z$ we need
the evaluation $w^*\mathcal P z$ of their cup product on the
three-cell. We explain the diagonal used here, cf.\
\cite[\S3.1]{Yan}. Zero surgery is aspherical. Indeed the torus
knot exterior fibers over the circle, and filling the longitude
caps the fiber to a closed surface of genus $(A-1)(B-1)/2\ge1$.
Thus the augmented cellular chains of the universal cover are a
free resolution.

Choose a vertex $o$ and a lift of each cell. On the chosen lifts
take the diagonal component of bidegree $(0,k)$ to be $o\otimes e^k$
for a cell $e^k$, and extend equivariantly for the diagonal action.
Let $E$ be the lift of the three-cell. Each term $\epsilon w R_j$
of its cellular boundary contributes
\[
                  \epsilon\,p(w)\otimes wR_j
\]
to the component of bidegree $(1,2)$ of the diagonal of $E$,
where $p(w)$ is the lifted edge path from $o$ to $wo$.
Its first boundary is $\epsilon(wo-o)\otimes w R_j$, exactly
the required difference in bidegree $(0,2)$. These choices extend
to a diagonal chain map. In increasing total degree, solve the
chain map equation in increasing first degree. At first degree
zero the discrepancy has zero augmentation in the first factor.
At each subsequent step the discrepancy is a cycle there by the
previous equation. Exactness in that factor supplies a preimage,
and we extend from the chosen lifts by equivariance. The comparison
theorem for free resolutions makes this diagonal chain homotopic
to a geometric one.

The coefficients of $p(w)$ are the Fox derivatives, so each term
contributes $\epsilon P_i(w)^*\rho(w)$ to entry $(i,j)$ of
$\mathcal P$. The first column in \eqref{eq:sphere} gives
$-P_i(x^s)^*X^s$. For the second, the Fox product rule gives
\[
 P_i(\mu^{N_0})^* M^{N_0}
 -P_i(\mu^{N_0+1})^* M^{N_0+1}
               =-P_i(\mu)^* M^{N_0+1}.
\]
Using $S_k[Z]^*Z^k=ZS_k[Z]$ for a unitary $Z$ now gives
\begin{equation}\label{eq:pd}
 \mathcal P=
 \begin{pmatrix}
       -X S_s[X]&-\lambda_0 X S_s[X]Y^b\\
        0&-\lambda_0 Y S_b[Y]
 \end{pmatrix}.
\end{equation}

\subsection{The angular residue}

\begin{lemma}\label{lem:matrix}
At $t=e(\theta)\ne1$ the local twisted module is supported on
$C_{cB}$. At a nonzero $\theta\in C_{cB}$ its local signature is
\[
      -\sgn\!\left(\ii (I-X^{-s})(I-M^{-1})^{-1}(I-Y^{-b})\right).
\]
\end{lemma}

\begin{proof}
Work over the local ring at $t=e(\theta)$. The matrix $I-M$ is
invertible because $\det(I-M)=1-t$. Hence the columns of
\[
 Z=\binom{I}{-\lambda_0^{-1}(I-M)^{-1}(I-X^s)}
\]
are a basis for $\ker d^2$. Over the fraction field put
\[
                W=\binom{(I-X)/(1-\lambda_0)}{0}.
\]
Equation~\eqref{eq:complex} gives $d^1W=Z$. Indeed
$S_A[X](I-X)=(1-\lambda_0)I$ and
$S_{N_0}[M]=(1-\lambda_0)(I-M)^{-1}$. This proves the support
assertion and supplies a Bockstein primitive for every generator.

Under Poincar\'e duality $H^2$ identifies with the twisted first
homology. In the cohomological definition of the Blanchfield form
\cite[\S3.1]{BCP2}, reduce the primitive modulo the local ring,
take its cup product with the cocycle, and evaluate on the
fundamental class. In our column convention this gives
$W^*\mathcal P Z$ on the generators, up to the orientation sign
in Lemma~\ref{lem:cell}. Passing between left columns and right
rows by $v\mapsto v^*$ conjugates the value by the Laurent
involution, which fixes the real parameter $h$ and preserves
Hermitian inertia.

By \eqref{eq:pd}, the first block of $\mathcal P Z$ is
\[
   X S_s[X]\bigl(-I+Y^b(I-M)^{-1}(I-X^s)\bigr)
       =X S_s[X]Y^b(I-M)^{-1}(I-Y^{-b}).
\]
Since $(I-X^s)Y^b(I-M)^{-1}=(I-X^{-s})(I-M^{-1})^{-1}$,
we obtain
\begin{equation}\label{eq:pairing}
   W^*\mathcal P Z=
      \frac{\lambda_0}{1-\lambda_0}
       (I-X^{-s})(I-M^{-1})^{-1}(I-Y^{-b}).
\end{equation}
In particular this formula makes sense when $I-Y$ is singular.
At a root of $1-\lambda_0$ it has at most a simple pole. By
nonsingularity the uniformizer kills the local module, since it
kills all the pairing values. The radical of the residue on the
generators is exactly the kernel of their map onto the module.
Thus zero eigenvalues account for redundant generators, and the
nonzero inertia computes the local signature up to sign.

For $t=e(\theta)\exp(\ii h)$ the coefficient of $1/h$ in
\eqref{eq:pairing} is $\ii H/(cB)$ with $H$ as in
\eqref{eq:inertia}. To fix the overall sign, use the trivial
character and the ordinary eigenline of $\cyc_n(t)$ with eigenvalue
$z=e(1/(AB))$ at $t=z^n$. On this line $X=z^B$, $Y=z^A$, $M=z$
and
\[
        \ii H=
        2\,\frac{\sin(-\pi s/A)\sin(-\pi b/B)}
                     {\sin(-\pi/(AB))}>0 .
\]
The ordinary jump at $1/(AB)$ is $-1$ by \eqref{eq:torus-j}.
This comparison can be made on the individual eigenline because
after $t=z^n$ all the cellular matrices split unitarily, and the
change of angular parameter has positive derivative. It fixes the
orientation convention once for the three-cell, independently of
the representation. The formula in the lemma follows.
\end{proof}

\subsection{The point \texorpdfstring{$t=1$}{t=1}}

\begin{lemma}\label{lem:one}
For $\alpha\ne0$ the length of the local twisted module at $1$
is $n-2-z_0$, where $z_0=\#\{j:\alpha_j=0\}$. For the trivial
character the length is zero.
\end{lemma}

\begin{proof}
Use the discrete valuation ring $\mathcal O=R_{(t-1)}$ and its
valuation $\nu$. For $\alpha\ne0$, $d^0$ is split injective over
$\mathcal O$. At $1$, the fixed space of $X$ consists of constants,
and $Y$ does not fix any nonzero constant vector. Likewise $d^2$
is split surjective. A common fixed row of $X^s$ and $M=X^sY^b$
at $1$ would be constant since $Bs\equiv1\bmod n$, and would also
be fixed by $Y^b$. As $b$ is a unit modulo $B$, this is impossible.
In both cases the rank modulo $t-1$ supplies a unit minor.

Thus $d^1$ induces a map of free $\mathcal O$-modules of rank $n$
from $C^1/\im d^0$ to $\ker d^2$. Its cokernel is $H^2$, whose
length is the valuation of the determinant in integral bases.
Over the fraction field use the images of the first $n$ coordinate
vectors in the source and the columns of $Z$ in the target. The
matrix in these bases is $S_A[X]$ by its first block row.

The determinant of the source basis relative to an
integral basis has valuation $\nu\det(Y-I)$, by adjoining the
columns of $d^0$. The target basis has determinant valuation
$-\nu\det(I-M)$. Indeed adjoining the last $n$ coordinate vectors
to $Z$ gives a matrix of determinant one, and their images under
$d^2$ are the columns of $\lambda_0(I-M)$. The length is therefore
\begin{align*}
 \nu\det S_A[X]-\nu\det(Y-I)-\nu\det(I-M)
    &=\nu\left(
       \frac{(1-t^{cB})^n}
       {(1-t^B)(1-t)\prod_j(1-t^c e(\alpha_j))}
          \right)\\
    &=n-2-z_0 .
\end{align*}
Here $\det(I-X)=1-t^B$ by the single cycle of $X$.
For the trivial character, after $t=z^n$ the ordinary variables
above $1$ are $n$th roots of unity, none a root of the Alexander
polynomial. This gives length zero.
\end{proof}

\end{document}